\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=1.15in,right=1.15in,top=1.10in,bottom=1.08in,
  headheight=14pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,66,94}
\usepackage{fancyhdr}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={The permanent graph lies outside the complex polynomial hierarchy},
 pdfauthor={Sayed Barez}]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\bc}{\underline L}
\newcommand{\Per}{\operatorname{per}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\PAR}{\mathsf{PAR}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The permanent graph lies outside the\\[3pt]
complex polynomial hierarchy\par}
\vspace{10pt}
{\large Sayed Barez\par}
\vspace{4pt}
{December 11, 2026\par}
\end{center}
\begin{abstract}
We prove that $\mathsf{PH}_{\mathbb C}\subsetneq\mathsf{PAR}_{\mathbb C}$ in the Blum--Shub--Smale model. The separating language is the graph of the permanent. Our main result converts a quantified decision procedure for the graph of a degree-$d$ polynomial into an approximating arithmetic circuit of size $(N+1)^{O(k+1)}(d+1)^{O(1)}$, where $k$ counts quantifier blocks and $N$ bounds the total number of coordinates and the cost of each computation path. It suffices that the graph be an irreducible component of the Zariski closure of either answer. The proof follows a generic point through projections and complements. When a fiber loses all its witnesses, we account for witnesses that escape to infinity and for finite limits at which the inner predicate fails. The degree-component lower bound of OpenAI then gives an $\Omega(\log n/(\log\log n)^2)$ lower bound on the number of blocks for the $n\times n$ permanent when $N$ is polynomial in $n$.
\end{abstract}

\section{Introduction}

How many alternations of complex witnesses does it take to verify the value of a permanent?
For $X=(x_{ij})\in\C^{n\times n}$ write
\[
  \Per_n(X)=\sum_{\sigma\in S_n}\prod_{i=1}^n x_{i,\sigma(i)},
  \qquad G_n=\{(X,y):y=\Per_n(X)\}.
\]
A parallel machine can evaluate every product simultaneously and add the results in a balanced tree. A verifier in the complex polynomial hierarchy can instead quantify over tuples of complex numbers, alternating existential and universal choices a fixed number of times. We prove that every fixed number of blocks is insufficient.

\begin{mainthm}[Separation]\label{thm:main}
In the equality-test Blum--Shub--Smale model over $\C$, the language
$G=\bigsqcup_{n\ge1}G_n$ satisfies
\[
  G\in\PAR_{\C}\setminus\PH_{\C},
  \qquad\text{and hence}\qquad
  \PH_{\C}\subsetneq\PAR_{\C}.
\]
More precisely, consider any family of quantified arithmetic decision procedures for $G_n$ with polynomially many coordinates and polynomial cost per path. Even with nonuniform procedures and arbitrary complex constants, the number $k_n$ of quantifier blocks satisfies
\[
 k_n=\Omega\!\left(\frac{\log n}{(\log\log n)^2}\right).
\]
\end{mainthm}

The proof separates the geometric question from the arithmetic lower bound. We first bound the border complexity of any polynomial whose graph occurs as a component of the closure of one answer. The main difficulty is to control the complement of a projection. For instance, the equations and inequations
\[
                xw=1,\qquad z\ne0
\]
have a witness $w$ precisely when $xz\ne0$. Along $x=0$ the witness escapes to infinity. Along $z=0$ with $x\ne0$ it has a finite limit that fails the inequation. Taking the closure of the witness set before analyzing rejection would lose the second component.

We handle both cases by first cutting a dominant family of witnesses to the dimension of the base. Each exceptional set then projects into a proper closed subset after taking closure. We repeat on a smaller base until we reach the desired component. To control the cost of this descent we represent a generic point as a specialization of a simple solution of polynomial equations. A change of parameters retains each old equation just once. This gives an additive cost at each geometric step, even when the intermediate varieties are singular or have large degree.

\paragraph{Earlier work.}
B\"urgisser \cite[Corollaries 4.1 and 4.4]{Bur} related deterministic graph testing to approximative complexity. Everett and Mithal \cite[Theorems B, C and F]{EM} excluded the permanent graph from $\NP_\C$ and $\mathsf{coNP}_\C$ and established a real graph transfer for one block and for an existential block followed by a universal block. Their real lower bound also excludes complex $\exists\forall$ tests for the full permanent graph. Indeed, restrict the matrix and claimed value to real inputs, represent each complex witness and constant by two real coordinates, and simulate each arithmetic operation and equality test with constant overhead. The squared modulus of every divisor is nonzero along the simulated path.

The research notes \cite{Campaign} treat complex existential images, omitted boundaries and prefixes with restricted universal challenges. Here every block ranges over a full complex affine space. The induction treats both answers relative to an arbitrary irreducible base, which allows either order of quantification. The separation concerns complex inputs. It does not resolve Boolean $\mathsf P$ versus $\mathsf{NP}$ or distinguish adjacent levels of the complex hierarchy.

\section{From quantified predicates to circuits}\label{sec:model}

A predicate on affine space has a prenex prefix of $k$ blocks, each quantifying a tuple over $\C$, followed by a finite arithmetic decision tree. A path uses binary arithmetic $+,-,\times,/$, complex constants, and equality or disequality tests. Division is defined whenever the path takes that operation. Let $N\ge 2$ bound both the total number of free and quantified coordinates and the cost of each path, counting operations and tests. The number of paths and the intermediate degrees are unrestricted. Acceptance and rejection define constructible sets. This follows by clearing denominators on paths and applying Chevalley's theorem \cite[Tag 054K]{Stacks} to coordinate projections of affine spaces (morphisms of finite type), with complements for universal blocks. All closures of sets below are Zariski closures.

For $f\in\C[X_1,\ldots,X_r]$ of total degree at most $d$, let $\bc_d(f)$ be the least size of a division-free arithmetic circuit template with the following properties. Its scalar slots vary over $\C$, it uses binary addition, subtraction and multiplication with sharing, and its output has degree at most $d$ for every choice of slots. The coefficient vector of $f$ belongs to the closure of the image of its coefficient map. We count input variables and scalar slots as well as arithmetic gates.

\begin{mainthm}[Graph transfer]\label{thm:transfer}
Let $T\subseteq\A^{r+1}$ be the acceptance set of such a predicate. If
$\Gamma_f=\{(x,y): y=f(x)\}$ is an irreducible component of
$\cl T$ or of $\cl{\A^{r+1}\setminus T}$, then
\begin{equation}\label{eq:transfer}
 \bc_d(f)\le (N+1)^{O(k+1)}(d+1)^{O(1)}.
\end{equation}
The implied constants are absolute. With the same bound on size, a circuit over $\C((\eps))$ computes $f+\eps g$ with $g\in\C[[\eps]][X_1,\ldots,X_r]$.
\end{mainthm}

It suffices for either answer to agree exactly with the graph over a nonempty Zariski open subset of $\A^r$. On that open cylinder the answer closure is the restricted graph. It is irreducible and closed there, so its closure in the whole space is a component. Merely containing a dense subset of the graph is insufficient, since a larger component can contain the entire graph.

\subsection{Application to the permanent}\label{sec:separation}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:transfer}]
We use the standard definitions in \cite[Section 2]{KP} and \cite[p.~33]{Sch}. A fixed level of $\PH_\C$ has a fixed number of alternating blocks of polynomial length followed by a polynomial-time complex verifier. At each input length, unfolding the verifier gives a tree of the kind above. The input length $n^2+1$ is polynomial in $n$. The graph $G_n$ is an irreducible closed variety isomorphic to $\A^{n^2}$ by projection. Applying \eqref{eq:transfer} with $d=n$ gives
\begin{equation}\label{eq:cost}
 \log(1+\bc_n(\Per_n))
 \le C\big((k_n+1)\log(N+1)+\log(n+1)\big)
\end{equation}
for an absolute constant $C$.

OpenAI \cite[Theorem 1.1]{OAI} proves that the degree-$n$ component border size of $\Per_n$ over $\C$ is at least
\[
 \exp\!\left(c\,\frac{(\log n)^2}{(\log\log n)^2}\right)
\]
for some $c>0$ and all sufficiently large $n$. The field has characteristic zero. The cited size counts binary arithmetic gates, permits free inputs and allows other degrees in the output. Projection onto the degree-$n$ coefficients is linear and sends the closure of a coefficient image into the closure of its projection. Since $\Per_n$ is homogeneous, this lower bound applies to $\bc_n(\Per_n)$. Comparing with \eqref{eq:cost} for $N=n^{O(1)}$ gives the asserted bound on $k_n$. In particular $G\notin\PH_\C$.

For parallel membership, use $n$ strings of $\lceil\log_2(n+1)\rceil$ bits to index the leaves of a balanced addition tree. Each string encodes a column. Give the leaf value zero if a column is outside $[n]$ or two columns coincide. Otherwise multiply the $n$ selected entries, one per row, in a balanced tree. The sum contains each permutation product once. A final equality test compares it with $y$. Invalid input lengths are rejected. The depth is $O(n\log(n+1))$. The indices, validity test and local wiring take polynomial time to compute from a gate address and input length. This gives a uniform family of polynomial-depth algebraic circuits, as required for $\PAR_\C$. The inclusion $\PH_\C\subseteq\PAR_\C$ follows from quantifier elimination \cite[eq.~(1.5)]{Sch}.
\end{proof}

\paragraph{A second derivation of strictness.}
The Laurent-series conclusion of Theorem~\ref{thm:transfer} also gives a proof using Claude's approximation bound \cite[Theorems 1.1 and 1.4, Definition 1.3]{Claude}. Over $\C$, every circuit approximating $\Per_n$ in that sense has more than $n^{c'(\log_2 n)^{1/3}}$ gates for some $c'>0$ and all large $n$. One shared $-1$ and at most two gates per subtraction convert our circuits to the addition and multiplication convention, with inputs already counted. This gives $k_n=\Omega((\log n)^{1/3})$ independently of \cite{OAI}.

\section{Presentations and changes of parameters}\label{sec:present}

Sections~\ref{sec:present}--\ref{sec:induction} prove the geometric part of Theorem~\ref{thm:transfer}. We keep only a generic point of the component we want. A square polynomial system will describe that point before specialization. We require its root to be simple over a field of series, even when the point obtained after specialization lies on a singular fiber.

Work first over a small algebraically closed subfield $K\subset\C$ containing the relevant constants and coefficients. Initially one can take the algebraic closure in $\C$ of a finitely generated field. We may adjoin finitely many independent transcendental elements and take algebraic closure again. We include all coefficients of the predicate and the target graph in the initial field. At each input length there are only finitely many, even if the tree is large. Irreducible varieties over an algebraically closed field remain irreducible under extension. Component decompositions and the closures of constructible sets therefore commute with our changes of algebraically closed base field. Indeed, express a constructible set as a finite union of nonempty opens in irreducible closed subvarieties and extend each piece. We test constructible conditions at generic points in algebraically closed extensions. In particular, a constructible subset of an irreducible variety is dense exactly when it contains the generic point, equivalently when it contains a dense open subset.

\subsection{What a presentation records}

For an independent tuple $u=(u_1,\ldots,u_m)$ put
\[
 F_0=\cl{K(u)},\qquad
 F_i=\bigcup_{e\ge1} F_{i-1}((t_i^{1/e}))\qquad (1\le i\le h).
\]
Here the bar on a field denotes algebraic closure. We take compatible roots of each $t_i$. All fields are algebraically closed by the characteristic-zero Newton--Puiseux theorem \cite[Section 4.1]{Puiseux}, applied successively with algebraically closed coefficient fields. The constant tower $H_i$ is built in the same way starting from $H_0=K$.

At level zero every element is integral and residue is the identity. An element at level $i$ is integral if its $t_i$-order is nonnegative and its constant coefficient is integral at level $i-1$. The residue $\res$ is the result of taking these constant coefficients successively down to level zero. This is a ring map on the resulting valuation ring. A positive outer order gives zero residue even if higher coefficients have poles at inner levels. At every level an integral element with nonzero final residue is a unit of this ring, as one sees by taking inverses from the outermost level inward.

\begin{definition}
A presentation of an irreducible closed affine variety $U$ of dimension $m$ consists of the parameters $u$, a square system of polynomial equations
\[
 E(u,a)=0,\qquad E=(E_1,\ldots,E_q),\quad a=(a_1,\ldots,a_q),
\]
given by shared division-free arithmetic circuits over $H_h$, and a chosen root $a\in F_h^q$ with $\det E_a(u,a)\ne0$. A designated tuple $p$ of coordinates among $(u,a)$ must be integral and $P=\res p$ must be generic on $U$ over $K$. The size counts parameters, variables, equations, scalar slots and gates with sharing. The chosen root specifies a branch. The size counts the system and the designated coordinates, independently of the lengths of series expansions.
\end{definition}

Auxiliary coordinates may have poles. There is no bound on ramification, pole order or algebraic degree. Affine space uses just its coordinates as parameters and the empty system. Products with affine space add independent parameters, extending the coefficient fields accordingly. Hiding coordinates is free. For a rational function $A/B$ defined at $P$, add the equation $B(p)b-A(p)=0$ for its value $b$. The diagonal derivative $B(p)$ has nonzero residue, so this preserves simplicity and gives the desired residue.

\subsection{Making a transcendence basis exact}

The visible coordinates can be generic only after specialization. To cut by an equation $g=0$, we will first make $g$ itself an independent parameter before specialization. The next lemma performs the change while preserving the invertible Jacobian at the chosen branch.

\begin{lemma}[Exact parameters]\label{lem:parameters}
Suppose $r=(r_1,\ldots,r_m)$ consists of rational functions defined at $P$ whose values there form a transcendence basis of $K(U)$ over $K$. One may take new independent parameters $v$, retain the old system once, turn $u$ into unknowns and append the equations $r(p)=v$ with denominators cleared. The enlarged system has a simple root giving a presentation of $U$. Its additional cost is bounded by the cost of the new coordinates, equations and numerator and denominator circuits.
\end{lemma}
\begin{proof}
The commuting derivations $D_j=\partial/\partial u_j$ extend uniquely to $F_0$ by separability and then coefficientwise up the tower, fixing $H_h$. They preserve integrality and commute with all partial residues, since they introduce no new exponents. Write $R_h=r(p)$ and $R_i$ for its partial residue in $F_i$. The matrix $D R_0$ is invertible. Indeed $F_0$ is algebraic and separable over both $K(u)$ and $K(R_0)$, so the differentials of either tuple form a basis of the same space of differentials over $K$. Thus every $D R_i$ has nonzero determinant.

Let $F'_i$ denote the corresponding tower on $v$. Choose a $K$-isomorphism $\phi_0:F_0\to F'_0$ carrying $R_0$ to $v$. We construct embeddings $\phi_i:F_i\hookrightarrow F'_i$ which carry $R_i$ to $v$ and fix $H_i$. Compatibility means that taking the outer residue after $\phi_i$ has the same effect as applying $\phi_{i-1}$ after the outer residue. On the coefficient subfield itself $\phi_i$ may differ from $\phi_{i-1}$ by positive powers of $t_i$. Assume $\phi_{i-1}$ carries $R_{i-1}$ to $v$ and fixes the constant tower. For $i\ge1$ choose $e$ clearing the exponent denominators of the finitely many entries of $R_i$ and put $s=t_i^{1/e}$. For a coefficient $c\in F_{i-1}$ form the formal Taylor map
\[
 \mathcal T(c)=\sum_{\alpha\in\mathbb N^m}
 \phi_{i-1}(D^\alpha c)\frac{\Delta^\alpha}{\alpha!}
 \ \in F'_{i-1}[[\Delta_1,\ldots,\Delta_m]] .
\]
Leibniz's rule makes this a ring homomorphism. Apply it coefficientwise to $R_i$ and subtract $v$. The resulting system in $(s,\Delta)$ vanishes at the origin and has $\Delta$-Jacobian $\phi_{i-1}(D R_{i-1})$ there. The formal implicit function theorem gives $\delta\in s F'_{i-1}[[s]]^m$ solving it. Equivalently, at each positive power of $s$ the same invertible matrix determines the next coefficient from earlier ones.

For clarity, extend this substitution to \emph{each} series separately. For $b=\sum_{\nu\ge \nu_0} c_\nu t_i^{\nu/b_0}$ with $b_0\ge1$, take $\ell=\operatorname{lcm}(e,b_0)$ and $w=t_i^{1/\ell}$. Define
\[
 \phi_i(b)=\sum_{\nu\ge\nu_0}
      \mathcal T(c_\nu)(\delta)\,w^{\nu\ell/b_0}
       \quad\in F'_{i-1}((w)),\qquad s=w^{\ell/e}.
\]
Each coefficient receives only finitely many contributions because $\delta$ has positive order and the outer exponents are bounded below. Passing to a common multiple of denominators leaves the image unchanged and verifies the field operations for any pair of series. The leading coefficient maps by $\phi_{i-1}$, proving injectivity. The map fixes $H_i$, carries $R_i$ exactly to $v$, and on integral elements induces $\phi_{i-1}$ after taking the outer residue. This construction requires no Taylor convergence assertion in a valuation of rank greater than one.

Apply $\phi_h$ to the old root and parameters. The result satisfies both systems, and its visible residue is $\phi_0(P)$. To check simplicity, temporarily use the rational equations before clearing denominators. With unknowns ordered as $(a,u)$, the Schur complement of $E_a$ in the enlarged Jacobian is the image of
\[
 r_u-r_a E_a^{-1}E_u=D R_h ,
\]
where the partial derivatives on the left treat $a,u$ as independent and the equality follows by differentiating $E(u,a)=0$ along the chosen root. Its determinant is nonzero. Clearing denominators multiplies rows at the root by nonzero factors. When $m=0$ there are no equations to append.
\end{proof}

\section{Divisors, images and slices}\label{sec:geometry}

\begin{lemma}[Specializing to a chosen divisor]\label{lem:divisor}
Let $g$ be a nonzero regular function on a presented irreducible affine $U$, and let $B$ be any irreducible component of its zero set. A presentation of $B$ costs only a change to coordinate parameters and $g$, together with one additional scalar slot.
\end{lemma}
\begin{proof}
Write $m=\dim U$. The principal ideal theorem gives $\dim B=m-1$. Choose $m-1$ ambient coordinates $v$ independent on $B$. Then $(v,g)$ is a transcendence basis on $U$. Indeed, in a putative nonzero polynomial relation divide out the highest common power of the last indeterminate. Since $g\ne0$ in $K(U)$, the remaining relation still holds, and restriction to $B$ contradicts independence of $v$.

Use Lemma~\ref{lem:parameters} to make $(v,g)$ exact parameters, writing $\lambda$ for the last parameter. Identify $K(U)$ with the field generated by the visible residue, so that $g$ there equals $\lambda$. We seek an embedding of $\cl{K(v,\lambda)}$ into the Puiseux field in a new $s$ over $\cl{K(v)}$ sending $\lambda$ to $s$ and specializing to the specified component.

The normalization of $U$ is finite \cite[Tag 0BXR]{Stacks}. It has a prime divisor over $B$ dominating it, by surjectivity, finiteness and preservation of dimension. Its local ring is a discrete valuation ring with fraction field $K(U)$. Here $g$ has positive order $e$, and independence of the residues of $v$ puts $K(v)$ in the ring with trivial valuation. The residue field $L$ is finite separable over $K(v)$. In the completion, lift a primitive element of $L$ by Hensel's lemma applied to its minimal polynomial over $K(v)$. This supplies a coefficient field isomorphic to $L$ fixing $K(v)$. Expansion in a uniformizer $\pi$ identifies the completion with $L[[\pi]]$.

Write $g=\pi^e b$ with $b$ a unit. Extend coefficients to $\cl{K(v)}$ and take an $e$th root of $b$ by Hensel's lemma. Now $\pi b^{1/e}$ is a uniformizer. Sending it to $s^{1/e}$ yields the desired embedding of $K(U)$ with $g=s$. The residues of the ambient coordinates generate the function field of $B$ inside $L$, so their specialized point is generic on $B$. Algebraic closedness extends the embedding to $\cl{K(v,\lambda)}$.

Apply this embedding coefficientwise at all old series levels, placing $s$ below them so its residue is taken last. Replace the parameter $\lambda$ by the scalar $s$. All nonzero Jacobian determinants remain nonzero under the embedding. The old scalar slots remain independent of $v$ because the embedding fixes $K$ and acts only on the coefficients beneath the old series variables. The images of the visible coordinates have nonnegative order at the new level after the old residues, since the ambient coordinate functions are regular at the chosen divisor. The resulting residue is generic on $B$. This also handles singular $U$ and zeros of arbitrary multiplicity.
\end{proof}

\begin{lemma}[Projection and slicing]\label{lem:slice}
Suppose $V$ is presented and $\pi$ is a coordinate projection with $D=\cl{\pi(V)}$. One change to coordinate parameters suffices to present $D$ or, after extending the constant field, a component of an affine coordinate slice of $V$ dominant and generically finite over $D$. The selected slice retains every constructible condition over the old field holding at the old generic point.
\end{lemma}
\begin{proof}
Choose a transcendence basis $b$ among the coordinates of $D$ and complete it by coordinates $c$ of $V$. Make $(b,c)$ parameters by Lemma~\ref{lem:parameters}. Regard $c$ as a tuple of independent constants and replace $K$ by $\cl{K(c)}$. This reclassifies parameter slots without changing their values, and $b$ remains independent. The projected point is generic in $D$ since its transcendence degree is $\dim D$. Hiding the other coordinates gives the first assertion.

For the second assertion keep all coordinates. The generic fiber of the coordinate map to $c$-space has integral coordinate ring, obtained by localization of $K[V]$ at the nonzero polynomials in $c$. Its dimension is $\dim V-|c|=\dim D$, and all its components after algebraic extension have this dimension. The retained point has that transcendence degree over the new field, hence is generic on one component. Dominance and equality of dimensions give generic finiteness. Constructible conditions remain true by the field embedding and the unchanged values of the tuple. Here and below we extend the base field for the entire construction, including all previously chosen targets. This is harmless by geometric irreducibility and the base-change observation at the start of Section~\ref{sec:present}. The finitely many new independent constants can be realized in $\C$ over the small field. The reclassified coordinates cost at most one scalar slot each.
\end{proof}

A rational change of affine chart is implemented by adjoining the new coordinates and hiding the old ones. The new variety is the closure of the transformed generic point. At a later specialization only the new visible coordinates must stay integral. This freedom is essential when the original affine coordinates acquire poles.

\section{Relative induction on the quantifier blocks}\label{sec:induction}

For an existential projection, the positive answer is an image. Its complement records the loss of \emph{every} witness. We will need the induction hypothesis for both answers on a base which may itself be the result of an earlier specialization.

\begin{proposition}[Relative component bound]\label{prop:relative}
Let $U$ be any presented irreducible closed affine variety in the free coordinates of a $k$-block predicate $T$. Every irreducible component of either
\[
 \cl{U\cap T}\qquad\text{or}\qquad \cl{U\setminus T}
\]
has a presentation of additional size at most $B_k=(N+1)^{O(k+1)}$. The bound is independent of the incoming presentation size.
\end{proposition}
\begin{proof}
In the recursion, $N$ bounds all currently free coordinates together with the remaining quantified coordinates. Hidden presentation variables never enter the predicate. We keep the following observation throughout. Write $A$ for the desired answer, and let $W$ be a component of $\cl{U\cap A}$. Deleting the other components gives a nonempty relatively open subset of the closure contained in $W$. The answer is dense there, so $W\cap A$ is dense in $W$. For every closed $U'$ with $W\subseteq U'\subseteq U$, it remains dense on $W$ inside $U'$. In fact
\[
       W\subseteq\cl{U'\cap A}\subseteq\cl{U\cap A},
\]
so maximality makes $W$ a component of the new closure as well.

\paragraph{No quantifiers.}
Choose a path giving the desired answer on a dense subset of $W$. Such a path exists by finiteness and irreducibility. Computing numerator and denominator pairs at every arithmetic gate gives a shared $O(N)$-size circuit for the path conditions. They consist of polynomial equalities, disequalities and the required nonvanishing denominators, including the numerators of divisors at division gates.

If $W\subsetneq U$, some equality on this path vanishes on $W$ without vanishing identically on $U$. Otherwise the nonvanishing conditions, all generically true on $W$, would give a dense open of $U$ taking this path, contradicting maximality of $W$. Apply Lemma~\ref{lem:divisor} to a component of this zero set containing $W$ and repeat there. Each step drops dimension and preserves the chosen dense path on $W$. At most $N$ steps suffice for either answer.

\paragraph{Projection and the positive answer.}
Write $T=\pi(S)$ for the existential projection along $w$ coordinates, where $S$ has $k-1$ blocks. A universal block interchanges the answers for the existential projection of the negated inner predicate. Negating a prenex predicate flips its quantifiers and terminal answer with unchanged cost.

For a component of $\cl{U\cap T}$ choose a component of
\[
 \cl{(U\times\A^w)\cap S}
\]
whose image has that closure. Such a component exists since the union is finite and taking the closure of an image is unchanged by first taking the closure of its source. Apply induction and Lemma~\ref{lem:slice}.

\paragraph{Projection and the negative answer.}
Let $W$ be a component of $\cl{U\setminus T}$. If $W=U$, the given presentation suffices. Otherwise $T$ meets $U$ in a dense subset, since $\cl{U\setminus T}$ is proper. Since $U$ is irreducible and there are finitely many components, some component of $\cl{(U\times\A^w)\cap S}$ is dominant over $U$. Its generic point satisfies $S$. By induction and Lemma~\ref{lem:slice} obtain an irreducible closed affine $V\subset U\times\A^w$ dominant and generically finite over $U$, with $S$ true on a dense open of $V$. In particular $\dim V=\dim U$.

Let $\widehat V$ be the closure in $U\times\PP^w$, with homogeneous coordinates $[z_0:\cdots:z_w]$ and affine chart $z_0\ne0$. The projection of $\widehat V$ is proper and surjective, since its image is closed and dense. Put
\[
 I=\widehat V\cap\{z_0=0\},\qquad
 M=\cl{V\setminus S}^{\,V}.
\]
The affine chart $V$ is open dense in $\widehat V$, so $I$ is proper in $\widehat V$. Since $S$ contains an open dense subset of $V$, $M$ is proper in $V$. Both exceptional sets have dimension strictly less than $\dim U$ when nonempty. Over each point of $W\setminus T$ there is a projective point of $\widehat V$, and every affine point in that fiber fails $S$. Thus
\[
 W\ \subseteq\ \pi(I)\cup\cl{\pi(M)} .
\]
Indeed, $W\setminus T$ is dense in $W$ and $\pi(I)$ is closed by properness. Irreducibility selects a component $B$ of $I$ or $M$ with $W\subseteq\cl{\pi(B)}$.

\emph{At infinity.} Choose $j>0$ with $z_j\ne0$ at the generic point of $B\subset I$. Write $x_i=z_i/z_0$ for the original witness coordinates. On the overlap retain the base coordinates and use
\[
 z_0/z_j=1/x_j,\qquad z_i/z_j=x_i/x_j\quad (i>0,\ i\ne j).
\]
The overlap is dense in the new chart of $\widehat V$ since both charts meet the irreducible $\widehat V$. Its transformed closure is precisely that chart. Hide the old witness coordinates before applying Lemma~\ref{lem:divisor} to $z_0/z_j=0$. The piece of $B$ in this chart is a component of the divisor and has the same image closure as $B$. No equations for the projective closure are required.

\emph{In the affine chart.} For $B\subset M$, use induction on the already presented $V$ for the negative answer to $S$. The set whose closure we take is the actual constructible difference $V\setminus S$. Replacing $S$ by its closure could discard all these exceptional points, even when $I$ is empty.

In either case Lemma~\ref{lem:slice} presents $U'=\cl{\pi(B)}$ with
\[
 W\subseteq U'\subseteq U,\qquad \dim U'\le\dim B<\dim U.
\]
The strict inequality depends on slicing before compactification. By the initial observation we can repeat on $U'$ with the same $W$ and $T$. After at most $N$ drops we reach $W$. Each invocation of induction within a drop has only $k-1$ blocks.

\paragraph{Cost.}
A fixed polynomial $p(N)$ covers a bounded number of chart changes, coordinate or path reparameterizations, products, slices and projections, including any reclassified constants. Each step keeps every old equation once. In particular, changing parameters appends at most $N$ equations in visible coordinates. It does not substitute a copy of the old computation into each new equation. Derivatives used to prove simplicity require no gates in the presentation. There is at most one recursive call to obtain the dominant component and one more for the affine missing set per drop. Increasing $p$ to cover the positive case gives
\[
 B_0\le(N+1)p(N),\qquad B_k\le(N+1)(2B_{k-1}+p(N)).
\]
For instance, iterating gives $B_k\le 2(N+1)p(N)[2(N+1)]^k$. The estimate is additive in the incoming size, since the system passed to a second recursive call already contains the first call's equations and that second call charges only for additions. All choices are nonuniform.
\end{proof}

\section{From a simple root to an approximating circuit}\label{sec:extract}

It remains to recover a polynomial from the presentation of its graph. First we record the passage from coefficient closure to approximation in the Laurent-series model. It keeps the arithmetic circuit template fixed.

\begin{lemma}[A single Laurent parameter]\label{lem:bridge}
Let $\Psi:\A^a_\C\to\A^b_\C$ be the polynomial coefficient map of a fixed division-free template. For any $f\in\cl{\Psi(\A^a)}$ there are slot values $\gamma\in\C((\eps))^a$ with
\[
 \Psi(\gamma)\in f+\eps\C[[\eps]]^b .
\]
\end{lemma}
\begin{proof}
Close the graph of $\Psi$ in $\PP^a\times\A^b$ and call the resulting irreducible variety $Y$. Projection to the second factor is proper, so its image is the entire image closure. Choose a closed point $p$ over $f$. On the affine slot chart the graph is closed, so if $p$ is there we may use constant slots.

Otherwise let $D$ be the boundary of this chart in $Y$. There exists an irreducible curve through $p$ meeting $Y\setminus D$. To see this, take an affine neighborhood of $p$ in $Y$ of dimension $r\ge1$ and a finite surjective Noether normalization to $\A^r$. The boundary in this neighborhood has closed image of dimension less than $r$. Choose a line through the image of $p$ not contained in that closed image. The inverse image is cut out by $r-1$ equations, so a component through $p$ has dimension at least one. Finiteness gives dimension at most one and forces this component to dominate the line. Hence it meets the affine slot chart.

Normalize the curve and choose a point above $p$. Its completed local ring is $\C[[\eps]]$ for a uniformizer $\eps$. The affine slot coordinates are rational functions on the curve, hence Laurent series there. The output coordinates are regular at the chosen point with values $f$. The graph identity holds at the generic point of the curve, so substitution of the Laurent slots gives exactly those regular series. This leaves the template unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Apply Proposition~\ref{prop:relative} starting from affine space and use Lemma~\ref{lem:parameters} with the graph coordinates $X$ as parameters. The final presentation has size $L\le(N+1)^{O(k+1)}$. Its visible output $y$ has residue $f(X)$. For a new tuple $Z$ form
\[
 Y_{\le d}(Z)=\sum_{|\alpha|\le d}\frac{D^\alpha y}{\alpha!} Z^\alpha .
\]
Coefficientwise differentiation preserves integrality and commutes with residue. Thus the residue is $f(X+Z)$, and the translated polynomial $Y_{\le d}(Z-X)$ has residue $f(Z)$.

Here $X$ is a tuple of parameters in the coefficient field. Only $Z$ will be a tuple of circuit inputs. We compute this Taylor polynomial without enumerating its monomials. Take as scalar slots the chosen root $a$, the generic $X$, the equation constants and the entries of $J^{-1}$ for $J=E_a(X,a)$. Start with $a_0=a$. For $1\le j\le d$, writing $[\,\cdot\,]_j$ for the degree-$j$ homogeneous part in $Z$, set
\[
 a_j=-J^{-1}\left[E\left(X+Z,\sum_{i<j}a_i\right)\right]_j .
\]
Adding $a_j$ changes the degree-$j$ error by $Ja_j$ and leaves lower degrees fixed. This determines the unique solution through degree $d$ with constant term $a$. All equation constants lie in the constant tower and are fixed by the derivations. The formal Taylor homomorphism applied to $E(X,a)=0$ gives such a solution. By uniqueness the visible output coordinate of $\sum_{i=0}^d a_i$ is $Y_{\le d}$.

For each $j$ compute the homogeneous parts through degree $j$ at every gate by truncated convolution. This takes $O((L+1)(j+1)^2)$ gates, plus $O((L+1)^2)$ for the matrix product. Earlier corrections are shared. Including advice slots and the final translation costs
\[
 O\big((L+1)(d+1)^3+(L+1)^2(d+1)\big).
\]
To translate, feed $Z-X$ into this circuit in place of its inputs, using the same scalar slots for $X$. The homogeneous construction bounds the output degree even for arbitrary slot values, including choices that cease to satisfy the equations. Intermediate quantities may have poles.

To pass to complex coefficient closure, embed the small-base tower into the corresponding tower starting with $\cl{\C(X)}$, keeping $X$ algebraically independent over $\C$. Let $\Psi$ be the coefficient map of this template. Every complex polynomial relation vanishing on its image is an identity in the slots, since $\C$ is infinite. It therefore holds at the tower-valued advice. Although individual slots can have poles, the output coefficients are integral. Every relation is thus an equality in the valuation ring when evaluated on those coefficients. Taking residues fixes the complex constants and gives the same relation at the coefficient vector of $f$. Hence $f$ is in the complex image closure. Lemma~\ref{lem:bridge} gives the Laurent assertion at the same cost.
\end{proof}

\section*{Acknowledgments}
The author directed the project. OpenAI Codex was used extensively to develop and check the arguments and to write the manuscript.

\end{document}